\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz,hyperref,booktabs}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\W}{\mathcal W}
\newcommand{\Dset}{\mathcal D}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Xset}{\mathcal X}

\title{A bijection for the Kreweras--Niederhausen triples of lattice paths}
\author{Vamshi Jandhyala}
\date{Version 1, 13 December 2026. Archived at \href{https://doi.org/10.5281/zenodo.25140839}{doi:10.5281/zenodo.25140839}}

\begin{document}
\begin{abstract}
Kreweras and Niederhausen proved in 1981 that the number of triples $(\alpha,\beta,\gamma)$ of lattice paths from
$(0,0)$ to $(m,n)$, with $\beta$ and $\gamma$ both weakly below $\alpha$, is
$\frac{(m+n+1)!\,(2m+2n+1)!}{(m+1)!\,(2m+1)!\,(n+1)!\,(2n+1)!}$. Their proof is algebraic. Stanley poses a
bijective proof as Problem~235 of his \emph{Bijective proof problems}, marks it as one for which no combinatorial
proof is known, and names it among the most interesting open bijections on his list. We give one. With $L=m+n+1$, pairs made of a binary word of length $L$ and one of length $2L$ are read as a walk
around a circle on which the short word goes round twice. A cycle-lemma cut, the exchange of two bits and a second
cut identify pairs of weights $(n,2n+1)$ with the disjoint union of pairs of weights $(n+1,2n)$ and $L$ copies
of the set of triples. Taking sizes gives
$L\,f(m,n)=\binom Ln\binom{2L}{2n+1}-\binom L{n+1}\binom{2L}{2n}$, which is the product formula.
\end{abstract}
\maketitle

\section{The question}

Take three lattice paths from $(0,0)$ to $(m,n)$ made of unit steps east and north, and require the second and the
third each to stay weakly below the first; the second and the third may cross each other freely. Write $f(m,n)$ for
the number of such triples. Kreweras and Niederhausen~\cite{KN} found that
\begin{equation}\label{eq:KN}
  f(m,n)=\frac{(m+n+1)!\,(2m+2n+1)!}{(m+1)!\,(2m+1)!\,(n+1)!\,(2n+1)!}.
\end{equation}
For $m=n=1$ there are two paths, $EN$ and $NE$. Below $NE$ lie both paths, and below $EN$ only $EN$ itself, so
$f(1,1)=2^2+1^2=5$, as \eqref{eq:KN} says: $\frac{3!\,5!}{2!\,3!\,2!\,3!}=5$. The diagonal values
$f(n,n)$ are $1,5,84,2145,68068,\ldots$ (OEIS A111911~\cite{OEIS}).

Recording the $x$-coordinate of each north step turns a path into a weakly increasing sequence of $n$ values in
$\{0,\ldots,m\}$, and a path lies below another when each of its values is at least the other's. So $f(m,n)$ is the
number of order-preserving maps from $V\times[n]$ to the chain $\{0<1<\cdots<m\}$, where $V$ is the three-element
poset with one minimum and two maximal elements. Hopkins~\cite[Theorem~3.6]{H} calls $V\times[n]$ a ``chain of V's'' and lists it among
the posets whose order polynomials have product formulas; of the original proof he writes that it ``uses some basic
$P$-partition theory together with a lot of clever algebraic manipulation and recurrences''. Wood, Blythe and
Evans~\cite{WBE} meet the same numbers as sums of squared weights in an exclusion process and indicate a proof by
comparing generating functions. Stanley~\cite[Problem~235]{Bij} asks for a
bijective proof. He marks the problem $[*]$, ``a combinatorial proof of the problem is not known'', and includes it
among ``the most interesting open bijections'' in his introduction. We give one.

\begin{theorem}\label{thm:main}
Let $L=m+n+1$ and write $\W(s,k)$ for the binary words of length $s$ with $k$ ones. Let $\Xset(m,n)$ be the set of
triples above. There is an explicit bijection
\[
  \underbrace{\W(L,n)\times\W(2L,2n+1)}_{\Dset}\;\longleftrightarrow\;
  \underbrace{\W(L,n+1)\times\W(2L,2n)}_{\Pset}\;\sqcup\;\bigl(\{0,1,\ldots,L-1\}\times\Xset(m,n)\bigr),
\]
computed in linear time in each direction. Consequently
\begin{equation}\label{eq:identity}
  L\,f(m,n)=\binom Ln\binom{2L}{2n+1}-\binom L{n+1}\binom{2L}{2n},
\end{equation}
and \eqref{eq:KN} follows.
\end{theorem}

For $m=n=1$ the three sets have sizes $3\cdot20=60$, $3\cdot15=45$ and $3\cdot5=15$.

The idea is to read a pair $(a,b)$ of words, $a$ short and $b$ long, as a walk around a circle of $2L$ positions in
which $a$ is written twice along the top and $b$ once along the bottom, each position contributing a step
$a_i-b_i\in\{-1,0,1\}$. On $\Dset$ the steps add to $-1$, and the cycle lemma picks out one down-step. Exchanging the two bits at that step
moves the pair into $\Pset$, where the steps add to $+2$ and there are exactly two places to start a walk that
stays strictly positive. A pair in $\Pset$ comes from one input, or from two when its two good starts are diametrically
opposite. Each opposite pair, read from the start in the second half of the circle, is a triple of paths together
with a mark, one of $L$ positions. Figure~\ref{fig:heights} shows the mechanism on one example.

\section{Walks around a circle}

Fix $m,n\ge0$, put $L=m+n+1$ and $N=2L$, and index positions on the circle by $\mathbb Z/N$. For words
$a\in\{0,1\}^L$ and $b\in\{0,1\}^N$ the \emph{steps} are
\[
  s_i=a_{i\bmod L}-b_i\qquad(i\in\mathbb Z/N).
\]
The total $\sum_i s_i$ is $2\,|a|-|b|$, where $|w|$ counts the ones of $w$: it is $-1$ on $\Dset$ and $+2$ on
$\Pset$. \emph{Reading from} a position $u$ means taking the heights
\[
  h_0=0,\qquad h_k=s_u+s_{u+1}+\cdots+s_{u+k-1}\quad(1\le k\le N),
\]
so $h_k$ is the height after $k$ steps and $h_N$ is the total.

\begin{lemma}[cycle lemma]\label{lem:minus}
If the total is $-1$, there is exactly one position $r$ such that, reading from $r$, the first step is $-1$ and
$h_k\ge-1$ for $1\le k\le N$. It is found as follows: let $H_0,\ldots,H_N$ be the heights read from $0$ and let $k$
be the first index with $H_k=\min_j H_j$; then $r=k-1$.
\end{lemma}

\begin{proof}
The condition says that after the down-step at $r$, the next $N-1$ partial sums (starting at $r+1$) are nonnegative.
Starting at $r+1=k$, those sums are $H_j-H_k$ for $k<j\le N$ and $-1+H_j-H_k$ for $1\le j<k$ (the walk has
wrapped round and lost the total), $N-1$ sums in all. They are all nonnegative exactly when $H_j\ge H_k$ for $j>k$
and $H_j>H_k$ for $1\le j<k$. Since $H_N=-1$, the first condition forces $H_k\le-1<H_0$, so the second also holds
at $j=0$; together they say that $k$ is the first index of the minimum. That index is not $0$, so $r=k-1$ is a
position of $\mathbb Z/N$. The step $s_r$ is then the total minus a nonnegative sum, so $s_r\le-1$, hence $s_r=-1$.
\end{proof}

Call a position $u$ \emph{good} if, reading from $u$, every height $h_1,\ldots,h_N$ is strictly positive.

\begin{lemma}[two good starts]\label{lem:plus}
If the total is $+2$, there are exactly two good positions. If $u$ is good and $h$ is read from $u$, the other good
position is $u+k$, where $k=\max\{j:h_j=1\}$.
\end{lemma}

\begin{proof}
A good position exists: start just after the last index at which the heights read from $0$ attain their minimum.
Every later height is strictly above that minimum, and after wrapping round each sum gains the total $2$.

Now let $u$ be good with heights $h$, so $h_1=1$ (a positive first step), $h_N=2$, and $h_j\ge1$ for $j\ge1$. For
$0<j<N$, reading from $u+j$ gives the heights $h_i-h_j$ for $i>j$ and then $2-h_j+h_i$ after wrapping. The first group is
positive exactly when $h_i>h_j$ for all $i>j$; taking $i=N$ forces $h_j<2$, so $h_j=1$, and then the condition says
$h_i\ge2$ for all $i>j$. The wrapped heights are then $1+h_i\ge1$. So $u+j$ is good exactly when $j$ is the last
index with $h_j=1$. That index exists ($h_1=1$) and is less than $N$ ($h_N=2$), so there is exactly one other good
position.
\end{proof}

The proof counts positions, not distinct rotations of the words, so it holds for periodic words as well. Two good
positions are \emph{opposite} if they differ by $L$. For any two good positions $u\ne v$, exactly one of the
clockwise distances from $u$ to $v$ and from $v$ to $u$ is at most $L$, unless they are opposite, when both equal
$L$.

\section{The exchange}

The exchange at a position $r$ changes the bit $a_{r\bmod L}$ and the bit $b_r$. Since $a$ sits twice on the circle,
the first change affects the steps at $r$ and at $r+L$.

\begin{proposition}\label{prop:swap}
Let $\Pset^*$ be the set of triples $(p,q,u)$ with $(p,q)\in\Pset$, $u$ a good position of $(p,q)$, and the clockwise
distance from $u$ to the other good position at most $L$. The exchange at the position $r$ of
Lemma~\ref{lem:minus} is a bijection $\Dset\to\Pset^*$, $(a,b)\mapsto(p,q,r)$, and the inverse is the exchange
at $u$.
\end{proposition}

\begin{proof}
Let $(a,b)\in\Dset$ and let $r$ be as in Lemma~\ref{lem:minus}. Since $s_r=-1$ we have $a_{r\bmod L}=0$ and $b_r=1$;
setting $p_{r\bmod L}=1$ and $q_r=0$ gives $|p|=n+1$ and $|q|=2n$, so $(p,q)\in\Pset$. Reading from $r$, the step at
$r$ rises by $2$ (both bits changed there) and the step at $r+L$, the $(L+1)$st step, rises by $1$. Before the
exchange every height $h_k$, $k\ge1$, was at least $-1$. Afterwards
\begin{equation}\label{eq:after}
  h_k\ge1\quad(1\le k\le L),\qquad h_k\ge2\quad(L<k\le N).
\end{equation}
By~\eqref{eq:after}, $r$ is good. By Lemma~\ref{lem:plus} the other good position is $r+k$ with $k$ the last index at
height $1$, and the second half of \eqref{eq:after} gives $k\le L$. So $(p,q,r)\in\Pset^*$.

Conversely, let $(p,q,u)\in\Pset^*$ with heights $h$ read from $u$. Goodness gives $h_k\ge1$ for all $k\ge1$; the
distance condition says the last index at height $1$ is at most $L$, so $h_k\ge2$ for $k>L$. The first step is
$+1$, so $p_{u\bmod L}=1$ and $q_u=0$. Exchange them back: the heights drop by $2$ for $1\le k\le L$ and by $3$ for
$k>L$, so the new heights are all at least $-1$ and the first step is $-1$. This is the condition of
Lemma~\ref{lem:minus}, so $u$ is the distinguished position of the resulting pair, which lies in $\Dset$. The two
maps undo each other.
\end{proof}

By the remark after Lemma~\ref{lem:plus}, a pair in $\Pset$ whose good positions are not opposite appears in
$\Pset^*$ exactly once, and a pair whose good positions are opposite appears twice. Let $\Pset^*_0\subseteq\Pset^*$ keep,
for each pair, the triple with $u$ the qualifying good position when there is one, and with $u<L$ when the
positions are opposite; forgetting $u$ is a bijection $\Pset^*_0\to\Pset$. What remains is
\[
  \Pset^*_1=\{(p,q,u)\in\Pset^*: \text{the good positions of $(p,q)$ are $u$ and $u-L$, and } u\ge L\}.
\]

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.62cm]
  \draw[gray!35] (0,-1) -- (10,-1); \draw[gray!35] (0,1) -- (10,1); \draw[gray!35] (0,2) -- (10,2);
  \draw[->] (0,-1.8) -- (0,4.6); \draw[->] (0,0) -- (10.6,0) node[right] {$k$};
  \foreach \y in {-1,1,2,3,4} \node[left,font=\scriptsize] at (0,\y) {$\y$};
  \foreach \x in {1,...,10} \node[below,font=\scriptsize] at (\x,0) {$\x$};
  \draw[dashed,gray] (5,-1.8) -- (5,4.6) node[above,font=\scriptsize] {$k=L$};
  \draw[thick,dashed] (0,0) -- (1,-1) -- (2,-1) -- (3,0) -- (4,-1) -- (5,-1) -- (6,-1) -- (7,0) -- (8,1) -- (9,0) -- (10,-1);
  \draw[very thick] (0,0) -- (1,1) -- (2,1) -- (3,2) -- (4,1) -- (5,1) -- (6,2) -- (7,3) -- (8,4) -- (9,3) -- (10,2);
  \fill (5,1) circle (2.2pt);
\end{tikzpicture}
\caption{The pair $a=00110$, $b=0000111101$ ($m=n=2$, $L=5$) read from its distinguished position $r=6$:
before the exchange (dashed) every height is at least $-1$; after it (solid) the heights are at least $1$ up to
$k=L$ and at least $2$ beyond. The last visit to height $1$ is at $k=L$ (dot), so the two good positions $6$ and
$1$ are opposite, and this input lands in the extra summand.}
\label{fig:heights}
\end{figure}

\section{Opposite good positions are triples of paths}

Read a word as a lattice path, a one as a north step and a zero as an east step. A word of length $m+n$ with $n$ ones
is a path from $(0,0)$ to $(m,n)$, and path $\beta$ lies weakly below path $\alpha$ exactly when every prefix of
$\beta$ has at most as many ones as the prefix of $\alpha$ of the same length (both prefixes end on the same
diagonal $x+y=k$).

\begin{proposition}\label{prop:triples}
For each $j\in\{0,\ldots,L-1\}$, reading from $u=j+L$ gives a bijection between the pairs $(p,q)\in\Pset$ whose good
positions are $j$ and $j+L$ and the set $\Xset(m,n)$. Reading the circle from $u$, the two rows are
\begin{equation}\label{eq:rows}
  \begin{array}{c|c|c|c}
    1&\alpha&1&\alpha\\
    0&\beta&0&\gamma
  \end{array}
\end{equation}
with blocks $\alpha,\beta,\gamma$ of length $L-1=m+n$, and the triple is $(\alpha,\beta,\gamma)$.
\end{proposition}

\begin{proof}
Let $(p,q)$ have good positions $j$ and $u=j+L$, and read the heights $h$ from $u$. By Lemma~\ref{lem:plus} the last
index at height $1$ is $L$, so $h_L=1$ and $h_k\ge2$ for $k>L$; also $h_k\ge1$ for $k\ge1$. The first step is $+1$,
and so is the $(L+1)$st, since $h_{L+1}\ge2>h_L$. A step $+1$ needs a one above and a zero below, so the rows have
the form~\eqref{eq:rows}: the top row repeats because the top of the circle is $p$ written twice. The block
$\alpha$ has $|p|-1=n$ ones. The steps strictly between the two distinguished ones add to $h_L-h_1=0$, so $|\beta|=n$,
and those after the second add to $h_N-h_{L+1}=0$, so $|\gamma|=n$. For $1\le k\le m+n$ the prefix of length $k$
of $\alpha$ has $h_{k+1}-h_1\ge0$ more ones than that of $\beta$, and $h_{L+1+k}-h_{L+1}\ge0$ more than that of
$\gamma$. So $\beta$ and $\gamma$ lie weakly below $\alpha$.

Conversely, given $(\alpha,\beta,\gamma)\in\Xset(m,n)$, write the rows~\eqref{eq:rows} on the circle starting at $u$.
The top row is a word $p$ of length $L$ written twice, with $|p|=n+1$, and the bottom row is a word $q$ with
$|q|=2n$. Reading from $u$, $h_1=1$, $h_{1+k}=1+(\text{ones of }\alpha\text{ minus ones of }\beta\text{ in the first
$k$ letters})\ge1$, $h_L=1$, $h_{L+1}=2$, and similarly $h_{L+1+k}\ge2$, ending at $h_N=2$. So $u$ is good and the
last index at height $1$ is $L$; by Lemma~\ref{lem:plus} the good positions are $u$ and $u+L=j$. The two
constructions are inverse. For $L=1$ (that is, $m=n=0$) the blocks are empty and both directions still apply.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:swap} identifies $\Dset$ with $\Pset^*=\Pset^*_0\sqcup\Pset^*_1$. The first part is a copy of
$\Pset$. In the second, $(p,q,u)\mapsto(u-L,(\alpha,\beta,\gamma))$, with the triple read as in
Proposition~\ref{prop:triples}, is a bijection onto $\{0,\ldots,L-1\}\times\Xset(m,n)$. Every step is a scan of the
circle, so each direction takes $O(L)$ time. Taking sizes,
\[
  \binom Ln\binom{2L}{2n+1}=\binom L{n+1}\binom{2L}{2n}+L\,f(m,n),
\]
which is~\eqref{eq:identity}. The ratio of the first term on the right to the left side is
$\frac{L-n}{n+1}\cdot\frac{2n+1}{2L-2n}=\frac{2n+1}{2(n+1)}$, so
\[
  f(m,n)=\frac{1}{2L(n+1)}\binom Ln\binom{2L}{2n+1}
  =\frac{L!\,(2L-1)!}{(n+1)!\,(m+1)!\,(2n+1)!\,(2m+1)!},
\]
using $L-n=m+1$ and $2L-2n-1=2m+1$. This is~\eqref{eq:KN}. The single-product form in the middle is equivalent to
$\binom Ln\binom{2L-1}{2n}/((n+1)(2n+1))$, which Greubel recorded in OEIS A111910~\cite{OEIS} (2021); what the
bijection adds is the difference~\eqref{eq:identity}.
\end{proof}

\section{An example and remarks}

For the pair of Figure~\ref{fig:heights}, $a=00110$ and $b=0000111101$, the heights read from $0$ are
$0,0,0,1,2,1,0,-1,-1,0,-1$, the first minimum is at index $7$, and $r=6$. The exchange gives $p=01110$,
$q=0000110101$, with good positions $1$ and $6$. These are opposite and $6\ge L$, so the output is in the extra
summand with $j=1$. Read from position $6$ the rows are
\[
  \begin{array}{c|c|c|c}
    1&1100&1&1100\\
    0&1010&0&0011
  \end{array}
\]
and the output is $\bigl(1,(1100,1010,0011)\bigr)$: the path $NNEE$ with $NENE$ and $EENN$ below it. For an input
that lands in $\Pset$, take $a=01100$, $b=1010110010$: the distinguished position is $r=5$, the exchange gives
$(11100,1010100010)$ with good positions $5$ and $6$, and the clockwise distance from $5$ to $6$ is $1\le L$.

\begin{remark}
Fixing $j=0$ in Proposition~\ref{prop:triples} gives a bijection, with no marked position, between $\Xset(m,n)$ and
the pairs $(p,q)\in\W(L,n+1)\times\W(2L,2n)$ whose good positions are $0$ and $L$. Rotating the circle by $j$ positions carries these pairs to those with good positions $j$ and $j+L$, which
is where the factor $L$ in~\eqref{eq:identity} comes from.
\end{remark}

\begin{remark}
The identity~\eqref{eq:identity} expresses $L\,f(m,n)$ as a difference of two products of binomial coefficients, in the
manner of a reflection argument; the proof is a cycle-lemma argument in the tradition of Dvoretzky and
Motzkin~\cite{DM}. We have not found the difference form~\eqref{eq:identity} in the literature, nor any bijective or
other combinatorial proof of~\eqref{eq:KN}. The full text of~\cite{KN} was not available to us; Hopkins~\cite{H}
describes its proof as algebraic. A natural next question is whether
the same exchange carries a statistic, such as the area between the paths, that would give a $q$-analogue of
\eqref{eq:KN}.
\end{remark}

\section*{Verification and use of AI}

The maps of Theorem~\ref{thm:main} have been run in both directions on every input with $m+n\le10$ (931{,}964{,}002
objects on each side), checking that each composition is the identity and that the outputs are exactly
$\Pset\sqcup(\{0,\ldots,L-1\}\times\Xset)$, with $\Xset$ enumerated directly from the definition and not from the
formula. A second program, sharing no code with the first and written from the text of the proofs, implements the
forward map and checks for $m+n\le6$ that it is injective with image exactly
$\Pset\sqcup(\{0,\ldots,L-1\}\times\Xset)$; it also checks Lemmas~\ref{lem:minus} and~\ref{lem:plus} at every
position and good start, the identities~\eqref{eq:KN} and~\eqref{eq:identity}, and the worked examples. The programs are archived with this note at \href{https://doi.org/10.5281/zenodo.25140839}{doi:10.5281/zenodo.25140839} and at \url{https://github.com/jvvk/mathematics/tree/main/three-paths-bijection}.

\emph{Use of AI.} The construction and its proof were found by OpenAI's Codex from a brief prepared with Claude,
after two earlier rounds that gave bijections with a marked growth rule and a count-driven matching. Claude Opus 5.5
(Anthropic) checked every step by hand, wrote the independent verification program and drafted this note. The author
directed the work and is responsible for its content.

\end{document}